\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{A generating-space restriction in Paz's length problem at order 34}
\author{Zackary Loevseth}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Using the results of Vorotnikov, Glebskii, Shipova and Afanasev (VGSA), we prove a partial order-34 case of Paz's length bound: if a unital generating set $S\subseteq M_{34}(F)$ over any field $F$ satisfies $\dim_F\operatorname{span}(I,S)\ge4$, then its words of length at most 66 span the algebra. We refine a dimension estimate in the amplified companion filtration and use low-degree relations to enlarge any putative counterexample's generating space unless it has only two independent generators modulo the identity. Additional necessary restrictions on the remaining pair are included as supporting consequences. They do not exclude the surviving case of minimal-polynomial parameter 17 and length 67. This is a conditional-on-VGSA partial proof, not a proof of the unrestricted order-34 conjecture or a new formal verification.
\end{abstract}
\noindent\textbf{Setting and main theorem (Section 9).} Let $F$ be any field and $S\subseteq M_{34}(F)$ generate the full matrix algebra as a unital algebra. Let $L_i(S)$ be the span of all words of length at most $i$ (including the empty word $I$), with length $\ell$ the first index giving full dimension 1156. If $\dim_F\operatorname{span}(I,S)\ge4$, then $L_{66}(S)=M_{34}(F)$.

The proof uses the cited results of VGSA~\cite{vgsa}, notably Propositions 6.1, 7.1, 8.1, Proposition 5.1 and Corollary 4.3 and their repeated-minimum and simple-factor methods in Sections 3--6. Their Theorem 1.1 covers orders through 33 and odd orders through 43. Order 34 is the next even specialization, not a separately numbered conjecture. The unconditional upper bound 67 and surviving parameter pair below follow from VGSA, not from a new proof of their theorem. Their arguments are used as external dependencies and are not formally rebuilt here. Word-space ranks persist under scalar extension: even for an infinite generating set each word space has a finite basis of words, and its ambient-coordinate minors preserve rank. Retaining finitely many necessary letters suffices. Thus it suffices to work over the algebraic closure, with $D$ measured in the extended space. The conclusion descends by rank, not by a claim that the special basis descends.
\section{The only surviving
parameters}\label{the-only-surviving-parameters}

Scalar extension preserves every word-space dimension by the minor
criterion for rank. Work over an algebraic closure \(K\), an infinite
field. Put \(V=\operatorname{span}_K(S,I)\), \(L_i=V^i\), \(L_0=KI\) and
let \(\ell\) be the length. Write \(D\) for the maximum
minimal-polynomial degree in \(V\).

Suppose \(\ell\ge67\). VGSA Proposition 7.1 gives \(3\le D\le17\). Their
Proposition 8.1 applies with \(\alpha=3/\sqrt2\) by their Proposition
6.1. If \(D\le16\), (8.1) with \(k=2\) gives \(\ell\le31\alpha<67\). For
\(D=17\), (8.1) with \(k=1\) gives \(\ell\le32\alpha<68\). Equation
(8.2) gives \(\ell+\lceil\ell/16\rceil\le34\alpha\). At \(\ell=67\) this
is \(72\le34\alpha<73\). Thus we are left with exactly \[
 D=17,\qquad \ell=67,\qquad L_{66}\ne M_{34}(K).
\]

The idea is to retain extra early dimensions in the proof of VGSA
Proposition 6.1 when applied to their block companion construction.

\section{A companion with distinguishable
coefficients}\label{a-companion-with-distinguishable-coefficients}

Choose a basis \(I,A_1,\ldots,A_f\) of \(V\) and put \[
 A(x)=I+\sum_{i=1}^f A_i x^{257^{i-1}}=\sum_{i=0}^s B_i x^i,\qquad s=257^{f-1}.
\] Here \(f>0\) and missing coefficients are zero. For \(0\le b\le16\)
the coefficients of \(A(x)^b\) span precisely the span of \(Z^b\) for
\(Z\in V\). Indeed each multiplicity vector of the nonscalar letters has
a distinct base-257 code, and the scalar multiplicity follows from
\(b\). The coefficient is the sum of all products in the corresponding
orders. These are the coefficients of the generic homogeneous power,
hence span its values and are spanned by its values by polynomial
interpolation over \(K\). No factorial is divided out.

Let \(p\) be an arbitrarily large integer, \(t=p-s\) and \(N=34p\). Use
\(p\) blocks of size 34 numbered from 0, with inclusions \(E_i\) and
projections \(F_i\). Put \(E_p=0\), extend \(B_i=0\) for \(i>s\), and
define \[
 P E_i=E_{i+1}+E_0 B_{p-1-i},\qquad B=E_0,\quad C=F_{p-1},\quad Q=BC.
\] Write \(H_j=CP^jB\). As in VGSA (8.5), solving the block equations
for \((I-zP)^{-1}B\) gives \[
 \sum_{j\ge0}H_j z^j=z^{p-1}\sum_{b\ge0} R(z)^b,\qquad R(z)=z^p A(z^{-1}).
\] A term indexed by \(b\) has weight \(j+1\) in \([p+bt,(b+1)p]\).
These intervals for \(0\le b\le16\) are disjoint from each other and
from all later ones for large \(p\). In particular \(H_{2p-1-i}=B_i\)
for \(0\le i\le s\). The moments generate \(M_{34}\). The algebra of
\(P,Q\) contains every \(BXC\) because each product of moments
sandwiched between \(B,C\) is a word in \(P,Q\), and \(BIC=Q\).
Multiplication by \(P\) on the left and subtraction of
\(E_0 B_{p-1-i}XC\) produces all \(E_{i+1}XC\) inductively. Since
\(CP^a=F_{p-1-a}\) for \(0\le a<p\), right multiplication gives all
blocks. Thus \(P,Q\) generate \(M_N\).

All \(H_j\) belong to \(L_{16}\). In fact \(I-R(z)\) is in \(V\) at
every scalar argument and is invertible except at finitely many
arguments. Its inverse there is a polynomial of degree at most 16 in it
by the minimal polynomial. Apply any functional vanishing on \(L_{16}\)
to the rational moment series. The resulting rational function vanishes
at infinitely many points, hence vanishes identically. Its coefficients
give the assertion.

Write \(\lambda\) for the length of the pair. Some word \(w\) of length
at most \(\lambda\) has \(CwB\notin L_{66}\), since \(CM_N B=M_{34}\).
Splitting at occurrences of \(Q\) expresses \(CwB\) as a product of
\(r\) nonzero moments with weights \(j_i+1\) summing to \(|w|+1\). For
each use the degree bound \[
 b_i=\min\{16,\lfloor(j_i+1-p)/t\rfloor\}.
\] Indeed \(j_i+1\ge p\) and the series gives \(H_{j_i}\in L_{b_i}\).
Necessarily \(\sum b_i\ge67\) and \(r\ge5\). By VGSA Proposition 6.1, \[
 72t\le t\sum_i(b_i+1)\le |w|+1\le\lambda+1<34\alpha p+2<73t
\] for all sufficiently large \(p\). Consequently \(r=5\) and
\(\sum b_i=67\). For each moment only the term of index \(b_i\) can
contribute. Smaller indices have weight at most \(b_i p\) while
\(p+b_i t>b_i p\). A larger index would raise the total to at least
\(73t\). The coefficient observation now yields \(Z_1,\ldots,Z_5\in V\)
with \[
 Z_1^{b_1}\cdots Z_5^{b_5}\notin L_{66},\qquad
 0\le b_i\le16,\quad \sum b_i=67. \tag{1}
\] Indeed if all such products belonged to \(L_{66}\), so would the
product of moments. Also \[
 M:=\lambda-1\ge72(p-s)-2. \tag{2}
\]

\section{Ordered powers and extra
directions}\label{ordered-powers-and-extra-directions}

Work in the graded algebra \(\bigoplus_{i\ge0}L_i/L_{i-1}\) with
\(L_{-1}=0\). Denote degree-one symbols by lower-case letters. Every
such symbol has seventeenth power zero, by the minimal-polynomial bound.
This identity holds after any field extension by polynomial
interpolation. By (1) the graded product \(z_1^{b_1}\cdots z_5^{b_5}\)
is nonzero. Every contiguous factor is therefore nonzero.

Let \(x,y\) be independent indeterminates and let \(X,Y\) be the
degree-one symbols of \(A(x),A(y)\) over \(K(x,y)\). Some adjacent pair
in (1) has sum at least 26, since the sum of the four adjacent sums is
\(134-b_1-b_5\ge102\). Taking 26 letters across this pair gives a
nonzero product of two powers of degrees at most 16. By the coefficient
observation applied separately to both variables, \(X^aY^{26-a}\ne0\)
for at least one \(a\). Choose the largest such \(a\) and write
\(b=26-a\). Both \(a,b\) are between 10 and 16.

For \(0\le k\le10\) the \(k+1\) products \(X^i Y^{k-i}\) are
independent. In a supposed relation choose the smallest index \(i\) with
nonzero coefficient. Multiply on the left by \(X^{a-i}\) and on the
right by \(Y^{b-k+i}\). All higher indices give zero by maximality,
leaving a nonzero multiple of \(X^aY^b\).

Let \(W=V/KI\) be the degree-one space. For each \(1\le k\le9\) let
\(e_k\) be the dimension over \(K(x,y)\) of the span of \[
 X^a z_1^{j_1}\cdots z_r^{j_r}Y^b,\quad
 a+b+\sum j_i=k,\quad k+r\le10,\quad j_i\ge1,\quad z_i\in W,
\] minus \(k+1\). The case \(r=0\) is included, so \(e_k\ge0\). For
testing (3), the dimensions truncated at 5 are unchanged if \(X,Y\) are
replaced by two independent generic elements of \(W\). Indeed the ranks
are witnessed by minors with polynomial entries. For \(k\le9\) all
products can be represented by a finite list using interpolation in the
interior variables. To test whether \(e_k\) is at least a given number
up to 5 we only need minors of size at most \(k+6\). Degrees in each
endpoint variable are at most \(k(k+6)<257\) in those minors, so the
base-257 substitution loses no nonzero minor. This comparison suffices
below. More generally a larger base can be chosen from the beginning,
for instance \(257+16\cdot1156\), to test all minors at once.

We will prove the following restrictive budget. \[
 \sum_{k=1}^9 e_k\le4. \tag{3}
\]

\section{Turning graded dimensions into ordinary word-space
dimensions}\label{turning-graded-dimensions-into-ordinary-word-space-dimensions}

Let \(X_j'\) denote the word-space dimensions of \(P,Q\) at length
\(j\). For a block matrix encode its \((i,p-1-j)\) block as the
coefficient of \(x^i y^j\) in a matrix polynomial, with \(0\le i,j<p\).
This is a linear bijection.

For \(a,b\le11\), \(0\le v,w<p-12s\), and \(U\in M_{34}\), the image of
\[
 P^{ap+v}B U C P^{bp+w}
\] is exactly \(x^v y^w A(x)^a U A(y)^b\). To see this, from block zero
a path returning to block zero through a feedback step of index \(d\)
has length \(p-d\) and weight \(B_d\). After exactly \(a\) such returns,
the final forward run has length \(v+\sum d\). Fewer returns would leave
at least \(p\) steps, and more returns require at least
\((a+1)(p-s)>ap+v\). This proves the left formula, since summing all
orders gives the coefficients of \(A(x)^a\) even with reversed
multiplication order. On the right
\(CP^p=\sum_d B_d F_{p-1-d}=\sum_d B_d CP^d\). Iteration followed by the
remaining shift gives the right formula since \(w+bs<p\).

For each ordered product of degree \(k\le10\) take \(U=I\), giving word
length \(kp+v+w+1\). For each of the \(e_k\) additional independent
directions take the corresponding ordinary product
\(U=Z_1^{j_1}\cdots Z_r^{j_r}\) of lifts of the symbols. By Section 2
each \(Z_i^{j_i}\) is a linear combination of moments of weight at most
\((j_i+1)p\). Thus \(B U C\) is a combination of words of length at most
\(1+\sum_i(j_i+1)p\) by inserting \(Q\) between consecutive powers of
\(P\). The resulting length is at most \((k+r)p+v+w+1\).

The unshifted polynomials for the selected directions, including ordered
ones, are linearly independent over \(K(x,y)\). Projecting a relation to
its highest filtration degree gives the chosen graded independence, then
one descends. Their distinct monomial translates are consequently
independent over \(K\). At length \(12p\), take all shifts for the 66
ordered terms of degrees 0 through 10 and for all additional directions.
In degree 11 the same ordered independence proof gives at least 11
independent terms, taking the indices with \(i\le a\) and \(11-i\le b\)
for the maximal pair of sum 26. For those 11 terms take \(v+w\le p-1\)
within the allowed square. This gives \[
 X'_{12p}\ \ge\ (66+\textstyle\sum e_k+11/2)p^2-O(p),
\] where \(s\) is fixed. In particular if \(\sum e_k\ge5\), then for all
sufficiently large \(p\), \[
 X'_{12p}\ \ge\ (12p+1)(12p+2)/2 + (17/4)p^2. \tag{4}
\]

\section{A growth estimate with an early
surplus}\label{a-growth-estimate-with-an-early-surplus}

We detail the modification of VGSA Section 6 to justify that (4) is
impossible. For this section write \(X_j=X'_j\), \(w_j=X_j-X_{j-1}\),
\(N=34p\), \(M=\lambda-1\), \(J_0=12p\), \(B_*=N^2-(17/4)p^2\). By (2),
for sufficiently large \(p\), \[
 M\ge 2.1N,\qquad 2M^2>9B_*.
\] The second inequality holds since
\(2\cdot72^2=10368>9(1156-4.25)=10365.75\).

Let \(g\) be the first positive index with \(w_g\le g\). For \(j<g\) we
have \(X_j\ge(j+1)(j+2)/2\). In particular \(g<\sqrt2 N\). If (4) holds
then for \(J_0\le j<g\) we may add \((17/4)p^2\) to that lower bound by
summing the remaining increments.

As in VGSA Section 6.1 choose \(u=w_k\) minimal subject to \(w_k\le k\)
and \(k+w_k<M\). There exists such an increment below \(0.74N\). Indeed
set \(a=\lceil0.74N\rceil\). If none were below \(a\), then \(g\ge a\)
since \(2a\le M\). For \(a\le j\le M\), one would have
\(w_j\ge\min(a,M-j)\). Summing with the lower bound at \(a-1\) gives
\(X_M\ge a(M-a)>N^2\), since \(a\le N<M/2\) and \(0.74(2.1-0.74)>1\).
Thus \(u\le g\le k\), as a smaller \(g\) than \(u\) would itself give a
smaller eligible increment. Also \[
 w_j\ge\min(u,M-j)\qquad (u\le j\le M).
\]

We use the repetitions constructed in VGSA Section 6.2, which require
only these choices and \(k+u<M\). For clarity, for the amplified word
spaces \(\mathcal L_j\) set \[
 \rho(i,s)=\min_{U\subseteq\mathcal L_s}
   \{\dim(U\mathcal L_1+\mathcal L_i)-\dim U\}.
\] Choose the last \(i<k\) with \(\rho(i,k)=\rho(i+1,k)\), then the last
\(s_0\) with \(k\le s_0<M\) and \(\rho(i,s_0)=\rho(i,s_0+1)=h\). These
exist by VGSA (3.2) and monotonicity, as the first sequence starts at 1
and ends at most \(u\le k\) and the second has more than \(u\) positive
entries at most \(u\). With \(c=i+s_0-k+1\) and \(m\) the first row
attaining \(h\) at column \(s_0\), their (3.4) and (6.6) give \[
 m<h\le u,\quad s_0+h\ge M,\quad c\ge s_0+h-u\ge M-u,\quad
 \rho(m,j)\ge\min(h,\lambda-j)\quad(0\le j<\lambda).
\]

We claim that the orders of the absolute simple factors of every
quotient action of VGSA Section 4 for these repetitions are bounded
independently of its auxiliary prime. If \(m+g\le c\), this is exactly
the first case of VGSA Section 6.3. Relations through degree \(g\)
transfer to each factor, so at most \(w_g\le g\) words of length \(g\)
are normal there. VGSA Lemma 2.1 bounds the factor order. In particular
this case holds for \(u\le J_0\), as follows. The ordinary summation
bound at \(g-1\) gives \(g^2+2(M-g)u\le 2N^2+u^2\). If \(g>M-2u\), its
left side would exceed \((M-2u)^2+4u^2\), since \(M-2u>u\). But
\((M-2u)^2+3u^2>2N^2\) for \(0\le u\le12p\) and \(M\ge71p\) (the minimum
at \(M=71p\) in this range occurs at \(u=12p\), giving
\(2641p^2>2312p^2\)). Thus \(g\le M-2u<c-m\).

Suppose \(c<m+g\). Now \(u>J_0\). The improved bound at \(g-1\), and
summation from \(g\) to \(M\), give \[
 B_*\ge g(g+1)/2+(M-u-g+1)u+u(u-1)/2\ge u(M-u).
\] Since \(2u<M\) and \(B_*<2M^2/9\), we have \(3u<M\). Put \(l=M-u-h\),
\(e=h-m-1\). Then \(l\ge u\ge h>m\), \(l+h\le c\), \(l+e<g\) and
\(l+2h\le M\). In particular \(J_0\le l<g\).

If a factor exceeds the threshold of VGSA Proposition 5.1, its
hypotheses hold by the preceding inequalities and VGSA (4.2), (5.1),
(5.2). Write \[
 r=\lfloor(h-1)/2\rfloor,\quad J=l+1-h,\quad Y_i=X_{l+i}-X_l-hi.
\] For \(1\le i\le r\) set \(t_i=h-1-i\ge i\). When \(i>e\) their (5.3)
at \(i,t_i\) gives \((t_i+1)Y_i\ge t_i(Y_{i-1}+J)\). When \(i\le e\),
\(l+i<g\) implies \(Y_i\ge Y_{i-1}+J\), which also gives that recurrence
as \(Y_0=0\) and all these early \(Y_i\) are nonnegative. Thus
\(3Y_r\ge(h-2)J\). For \(h=1,2\) this is immediate. Otherwise dividing
by \(t_i(t_i+1)\) and summing gives
\(Y_r/t_r\ge J\sum_{a=h-r}^{h-1}1/a\ge 2rJ/(h+t_r)\) by Cauchy--Schwarz,
and \(6rt_r\ge(h-2)(h+t_r)\) by the two parities of \(h\).

Keep the surplus in \(X_l\) and the actual increments up through
\(l+r\). Since \(M-u-l=h\), summing the remaining lower bounds gives \[
 2B_*\ge(l+1)(l+2)+2hr+2Y_r+2(h-r)u+u(u-1).
\] Using \(2r\le h\), \(h-u\le0\), and \(3l+2-u\ge4(l-h)/3\), the right
side is at least \[
 l^2+hu+h^2+u^2+\tfrac23 h(l-h).
\] Indeed \(2Y_r\ge\frac23(h-2)(l-h)\) for \(h\ge2\), and \(Y_r=0\)
suffices for \(h=1\). With \(x=M-3u\) and \(z=u-h\), the last display
minus \(4M^2/9\) equals \[
 \tfrac59 x^2+\tfrac43 xz+\tfrac23 z^2+\tfrac13 uz\ \ge0.
\] This contradicts \(2M^2>9B_*\). This proves the asserted uniform
bound on factor orders in the second case as well.

Finally VGSA Corollary 4.3 gives \(X_{s_0}\ge N(c-m)+X_m\). As
\(m<h\le g\) and \(h<N\), this is at least \(N(s_0-u+1)+h(h+1)/2\) by
adding the \(h-m-1\) integers from \(m+2\) to \(h\), each at most \(N\).
With \(v=M-s_0\le h\) the last \(v\) increments add at least
\(v(v-1)/2\). Hence \(N(M-u)\le N^2+v(N-v)\le5N^2/4\). This contradicts
\(M-u>(2.1-0.74)N\). Thus (4) is impossible, proving (3).

\section{A necessary square relation}\label{a-necessary-square-relation}

\textbf{Structural theorem.} In any order-34 counterexample the space
\(W\) has dimension at most 6. There are an integer \(2\le k\le6\), a
subspace \(J\subset W\) of codimension two and \(u\in W\setminus J\)
with the following properties in the graded algebra. For every
\(A,B\in W\), \[
 A^a v B^b=0 \quad(v\in J,\ a+b=k-1),
 \qquad
 A^a R B^b=0 \quad(R\in\mathcal R,\ a+b=k-2), \tag{5}
\] where \[
 \mathcal R=J\otimes W+W\otimes J+K(u\otimes u).
\] A tensor acts here by multiplying its two letters. Moreover these are
the full spaces of relations valid for all such paddings. In particular,
the degree-two map \(R\mapsto R B^{k-2}\) has rank three at a generic
\(B\). Thus the length bound holds whenever these conditions fail. This
includes all \(\dim V\ge8\).

First \(e_1=\dim W-2\), so (3) gives the dimension assertion and implies
\(e_k=0\) for some \(2\le k\le6\). Use independent generic \(X,Y\) in
\(W\) as justified after defining the \(e_k\). For \(j=1,2\), each
tensor \(T\in W^{\otimes j}\) has \[
 X^a T Y^b\in O_k=\operatorname{span}\{X^i Y^{k-i}:0\le i\le k\},\qquad a+b=k-j.
\] This follows by using \(j\) internal powers of degree one. Encode the
coefficients in the ordered basis as a homogeneous polynomial
\(F_a(s,t)\) of degree \(k\) in two commuting placeholders, with
\(s^i t^{k-i}\) representing \(X^iY^{k-i}\). Left multiplication by
\(X\) and right multiplication by \(Y\) give \(sF_a=tF_{a+1}\) by
independence in degree \(k+1\). Hence \[
 F_a=s^a t^{k-j-a}G,\qquad \deg G=j,
\] where \(G\) is independent of \(a\). For instance \(t^{k-j}\) must
divide \(F_0\) by iterating the identity. The map \(T\mapsto G\) has
rank exactly \(j+1\) since \(T=X^iY^{j-i}\) gives \(s^i t^{j-i}\).

Its kernel equals both the kernel of \(T\mapsto X^{k-j}T\) and that of
\(T\mapsto TY^{k-j}\). The former depends only on \(X\), the latter only
on \(Y\), so the kernel is defined over \(K\). Indeed choose a
nonvanishing pivot minor and write the unique reduced row echelon basis
for this kernel. Its entries lie in \(K(X)\cap K(Y)=K\) for independent
sets of scalar coordinates. Denote the fixed kernels by \(J,\mathcal R\)
respectively. The identities for the kernels specialize to all endpoints
by polynomial identity. Conversely a relation for all endpoints is in
the generic kernel. Further \(J\otimes W\subset\mathcal R\) since
\(vY^{k-1}=0\) implies \(v\otimes Y\) belongs to the fixed degree-two
kernel for generic \(Y\), and then for every \(Y\). Likewise
\(W\otimes J\subset\mathcal R\) by the left endpoint. Thus
\(\mathcal R\) modulo these two subspaces is a line in
\((W/J)^{\otimes 2}\).

We show that this line is generated by a square. Put \(H=W/J\). If a
spanning tensor \(R\) has rank one but is not a square up to scalar, it
has the form \(u\otimes v\) for a basis \(u,v\) of \(H\). Then
\(u\otimes w\) equals \(\sigma(w)\otimes u\) modulo \(R\) for all
\(w\in H\), with \(\sigma(\alpha u+\beta v)=\alpha u\). If the tensor
has rank two, choose a nonzero covector \(\phi\) with
\((\phi\otimes\phi)(R)=0\). Such a covector exists over the
algebraically closed field since this is a homogeneous quadratic in two
coordinates, possibly identically zero. Choose \(u\) spanning its kernel
and \(v\) with \(\phi(v)=1\). Then the \(v\otimes v\) coefficient is
zero and both mixed coefficients are nonzero by rank two. Solving for
\(u\otimes v\) again gives a linear map \(\sigma:H\to H\) with
\(\sigma(u)=u\) and the same congruence.

In either case lift \(u\) to \(W\) and lift \(\sigma\) to a linear map
\(W\to W\) by composition with the quotient and a linear section,
choosing the section to preserve the chosen lift of \(u\). Now
\(u w-\sigma(w)u\) is in the image of \(\mathcal R\). For every
\(d\ge k-1\), \[
 u w^d=\sigma(w)^d u .
\] Indeed telescope using \(\sigma(w)^i(u w-\sigma(w)u) w^{d-1-i}\),
each zero by (5), trimming any excess powers at the outsides. Also
\(v w^d=0\) for \(v\in J\). For \(w\notin Ku+J\), any \(z\in W\) is a
sum of a multiple of \(w\), a multiple of \(u\), and an element of
\(J\). Hence \[
 z w^d\in S_{d+1}+S_d u,\qquad S_d=\operatorname{span}\{w^d:w\in W\}.
\] This inclusion holds for all \(w\) by polynomial identity on the
dense open complement of \(Ku+J\), with the target space fixed.
Consequently \(W S_d\subset S_{d+1}+S_d u\) for \(d\ge k-1\). Induction
gives \[
 W^j S_d\ \subseteq\ \sum_{i=0}^j S_{d+j-i}u^i.
\] If \(d+j\ge33\) the right side vanishes, since every seventeenth
power is zero. But \(b_1+b_2+b_3\ge35\) and \(b_3+b_4\ge19\) in (1). One
of the prefixes ending with block 3 or 4 therefore has length at least
35 and ends in a power of length at least 10, contradicting the
inclusion. This rules out both nonsquare cases and proves the theorem.

\section{Removing an extra generator in the dimension
estimate}\label{removing-an-extra-generator-in-the-dimension-estimate}

In fact \(\dim W\le5\), so the conjectured length bound holds for
\(\dim V\ge7\).

If \(e_2=0\), we may take \(k=2\) throughout Section 6. Write \(R\) for
the preimage of \(J\) in \(V\). Then \(RV,VR\subset V\) and \(R\)
contains \(I\). Conversely a member of \(V\) multiplying \(V\) into
\(V\) on both sides belongs to \(R\) by the kernel characterization in
(5). This makes \(R\) a unital algebra by associativity. Its actions on
\(H=V/R\) are well-defined. For each \(r\in R\) denote the right and
left actions by \(A\) and \(B\). The balanced product identity gives \[
 Ax\otimes y-x\otimes By\in K(u\otimes u)\quad(x,y\in H)
\] by (5) in degree two. Apply a nonzero covector \(\phi\) with
\(\phi(u)=0\) in the second position. Choosing \(y\) with \(\phi(y)=1\)
shows \(A\) is scalar, say \(\chi(r)I\). Choosing any \(x\) independent
of \(u\) in the original identity gives \(B=\chi(r)I\). These actions
make \(\chi:R\to K\) a unital character.

If \(a\in\ker\chi\), then \(xa,ay\in R\) for all \(x,y\in V\).
Associativity of \(xay\) modulo \(R\) gives \[
 \chi(xa)[y]=\chi(ay)[x].
\] When \([x],[y]\) are independent both coefficients are zero. For
\([x]=0\) or \([y]=0\) the corresponding vanishing follows by
multiplicativity in \(R\). Thus \(\ker\chi\) is stable under \(V\) on
both sides and hence a two-sided ideal of \(M_{34}\). It is proper and
therefore zero. This proves \(R=KI\) and \(\dim W=2\) whenever
\(e_2=0\). In particular \(\dim W=6\) would force \(e_1=4\) and
\(e_2=0\) by (3), a contradiction.

\section{Five possible lists of forbidden
factors}\label{five-possible-lists-of-forbidden-factors}

\textbf{Further conclusion.} Some \(k\in\{5,6,7,8,9\}\) has
\(\dim L_k/L_{k-1}=k+1\). There is a basis of \(W\) starting with two
symbols \(U,Z\) such that all words of degree at least \(k\) vanish in
the graded algebra if they use any other basis letter, or if they
contain one of the factors in one of the following lists. One fixed list
applies to the entire algebra.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(UU,\ ZZZ,\ UZUZU\).
\item
  \(UU,\ ZZZ,\ ZZUZZ\).
\item
  \(UU,\ UZU,\ ZZZZ\).
\item
  \(UU,\ UZU,\ UZZU,\ ZZZZZ\).
\item
  \(UU,\ UZU,\ UZZU,\ UZZZU\).
\end{enumerate}

Here and below a degree-\(d\) word vanishing means its matrix product
belongs to \(L_{d-1}\). We do not assume the remaining words are
independent.

\subsection{Full degrees and propagation of
relations}\label{full-degrees-and-propagation-of-relations}

Call \(k\) full for this argument if \(\dim L_k/L_{k-1}=k+1\), and only
use this term for \(2\le k\le9\). If \(k\) is full, the kernel argument
of Section 6 works for \textbf{all} \(1\le j\le k\), as the entire space
in degree \(k\) is ordered. It produces subspaces
\(R_j\subset W^{\otimes j}\) of codimension \(j+1\) independent of the
endpoints. They obey \[
 R_j W+ W R_j\subseteq R_{j+1}\quad (j<k).
\] In fact for \(T\in R_j\), the identity \(T Y^{k-j}=0\) gives
\(T\otimes Y\in R_{j+1}\) by the characterization using the right
endpoint alone, and specialization gives the inclusion. The other side
is identical. Since \(R_k\) is precisely the kernel of multiplication
into degree \(k\), each relation of degree \(j\) now holds with
\textbf{arbitrary} surrounding letters in total degree at least \(k\).
Use a length-\(k\) window containing the relation. In particular one can
pass to the binary alphabet \(W/R_1\), where \(R_2\) reduces to a square
as in Section 6.

To locate a full degree, order a basis from least to greatest and split
words at strict ascents. Each weakly decreasing run is the
lexicographically largest term of the sum of all arrangements of its
multiset, obtained by polarization. A word with \(k\) letters from \(d\)
symbols has at most \(k-\lceil k/d\rceil\) strict ascents, since each
strictly increasing segment has length at most \(d\).

We use the following more precise count. Choose a basis with \(X\) least
and \(Y\) greatest, possible for generic endpoints. Partition any word
into its weakly decreasing runs. With \(d=2\), after stripping initial
\(X\)'s and terminal \(Y\)'s each remaining run contains a strict
descent, and hence at most \(\lfloor k/2\rfloor\) internal powers
suffice. With \(d=3,k=6\), five decreasing runs could occur only with
four strict ascents. The two strings of three successive increasing
letters then start with \(X\) and end with \(Y\), so stripping the ends
leaves at most four runs. For \(k\le5\) simply use \(k\) singleton
powers. These facts give a triangular spanning family in the free tensor
space by the lexicographically largest terms, each with coefficient one.
Thus \(e_k=0\) implies fullness for \(k\le5\), also for \(k\le7\) in the
binary case and for \(k=6\) on three letters.

If \(d=\dim W\ge4\), then \(e_1\ge2\) and \(e_2\ge1\) by Section 7.
Hence \(e_4=0\) or \(e_5=0\). For \(d=3\) we have \(e_1,e_2\ge1\), so
some \(e_k=0\) for \(4\le k\le6\). For \(d=2\) either some
\(4\le k\le7\) is full, or all four \(e_4,\ldots,e_7\) are positive and
(3) gives \(e_2=e_3=e_8=0\). Then \(2\) is full, so the square relation
is genuine from degree two. The degree-eight span test below shows \(8\)
is full. This proves existence of a full degree from 4 through 8.

\subsection{Two small span tests}\label{two-small-span-tests}

These tests are used only to pass from a zero \(e_j\) to fullness after
specified relations already hold. In degree 8 with \(UU\) forbidden, the
products with at most two internal powers span all 55 allowed binary
words at generic endpoints. In degree 9, one internal power suffices in
each of the following three settings: \[
 \{UU,ZZZ\},\qquad\{UU,UZU,ZZZZ\},\qquad\{UU,UZU,UZZU\}.
\]

Here is an integer certificate. Use \(X=Z+U\) and \(Y=Z-U\) for the
test. Independence of the endpoints is not required to exhibit a nonzero
minor. Index rows by allowed words in lexicographic order \(Z<U\).
Generate columns for \(a=0,\ldots,k\) and then \(b=0,\ldots,k-a\), in
increasing order. The coefficient for a word is
\((-1)^{\#U\text{ in the final }b\text{ positions}}\) times a zero-one
test on the middle \(m=k-a-b\) letters. For one internal power take in
turn the tests that their number of \(U\)'s equals \(0,\ldots,m\). For
two internal powers take every split \(1\le i<m\) in increasing order,
then all counts \(0,\ldots,i\) on the first part and inside that loop
all counts \(0,\ldots,m-i\) on the second part. No columns are added for
\(m<2\) in the two-power test. This is coefficient extraction in powers
of \(Z+tU\) with independent parameters. The following zero-based column
indices give square minors in the stated order of tests.

\textbf{8:} 0 1 2 3 4 8 9 10 11 17 18 19 38 39 40 44 45 46 62 63 67 68
87 88 91 92 95 96 111 114 117 132 134 136 138 148 149 162 163 180 185
200 204 252 253 264 279 283 322 332 366 439 459 538 693

\textbf{9a:} 3 4 5 12 13 21 22 29 35 36 41 46 49 52 57 66 80 102 116 144
165

\textbf{9b:} 2 3 12 20 21 28 35 41 45 49 52 65 101

\textbf{9c:} 0 1 2 3 10 11 19 20 27 28 34 35 40 45 49 52 55 64 72 79 100
108 115 136 143 164

Each determinant has absolute value one, verified by both included
scripts. Hence these spanning conclusions are valid in every
characteristic. If the displayed monomial relations are only some of the
true relations, passing to a further quotient preserves spanning.

\subsection{Classification through degree
five}\label{classification-through-degree-five}

Fix a full degree \(k\ge4\). Work with the binary relations \(R_j\)
after discarding \(R_1\). All dimensions in degree \(j\le k\) here refer
to the quotient by \(R_j\) and equal \(j+1\). At \(j=k+1\le10\) the
ordinary graded dimension is at least \(j+1\) by Section 3. This also
bounds the number of independent relations that can be forced by
multiplying relations from degree \(k\).

Begin with \(UU\) forbidden. More generally suppose the previously
imposed relations are precisely the prohibition of \(UZ^i U\) for
\(0\le i<r\), and \(r+2\le k\), for \(r=1,2,3\). In degree \(r+2\) only
\(r+4\) words survive them, so there is exactly one new relation \[
 F=a Z^{r+2}+\sum_{i=0}^{r+1} b_i Z^i U Z^{r+1-i}+e UZ^r U .
\] In degree \(r+3\) there are \(r+7\) words before imposing \(F\) (one
with zero \(U\)'s, \(r+3\) with one, three with two). Thus
\(ZF,UF,FZ,FU\) must be dependent modulo prior relations.

If \(a\ne0\), divide by \(a\) to normalize it to one. In a dependence
the coefficients of \(ZF,FZ\) are opposite, and cannot both vanish by
inspecting words with one \(U\). Write the dependence as
\(ZF-FZ+cUF+dFU=0\). The internal positions of a single \(U\) give all
\(b_i=b\), and the two extreme positions give \(c=b,d=-b\). The
coefficient at \(ZU Z^r U\) gives \(e=b^2\). Hence \(F=(Z+bU)^{r+2}\)
modulo previous relations. Replacing \(Z\) by \(Z+bU\) leaves the
previous prohibitions unchanged since extra internal \(U\)'s only
shorten the gaps.

If \(a=0\) and some \(b_i\ne0\), take the leading single-\(U\) monomial,
ordering first by fewer \(U\)'s being larger and then lexicographically
at a fixed length. This order is preserved in any surrounding context.
In every total degree at least \(k\), reduction strictly decreases the
word or kills it. A surviving word must avoid \(Z^i U Z^{r+1-i}\) for
that \(i\). If \(0<i<r+1\), every \(U\) with a \(U\) on each side has at
least \(r\) copies of \(Z\) on both sides, which is impossible. There
can be at most two \(U\)'s. The initial, intermediate and final runs of
\(Z\) have length at most 16. For \(i=0\) or \(i=r+1\) all internal gaps
between consecutive \(U\)'s must have size exactly \(r\). In that case
take the least \(m\ge17\) congruent to 1 modulo \(r+1\), so \(m\le20\).
The coefficient with the maximal possible number of \(U\)'s under the
gap restriction in \((Z+tU)^m=0\) leaves only
\(U(Z^r U)^{(m-1)/(r+1)}\). It vanishes inside any word of length at
least \(k\). Thus the part from the first to the last \(U\) has length
less than \(m\), with at most 16 other letters on either side. Both
cases rule out (1). Therefore \(a=0\) forces only the new prohibition
\(UZ^r U\).

This analysis through degree four shows that the possible previous
prohibitions are \(UU,ZZZ\) (already giving five allowed words of length
four), \(UU,UZU,ZZZZ\), or \(UU,UZU,UZZU\). If the full degree initially
found is 4 and there is no full degree from 5 through 7, then
\(e_5,e_6,e_7>0\): in degrees 6 and 7 the binary spanning argument
applies modulo the discarded letters. At least one of \(e_8,e_9\) must
now be zero by (3). The span tests give the required full degree 8 or 9.
Restart the classification with that degree. We may therefore take
\(5\le k\le9\).

The gap calculation above handles the last two sets of prohibitions
through degree five. For \(UU,UZU,ZZZZ\) exactly six words of length
five are already allowed. For \(UU,UZU,UZZU\) use \(r=3\).

For \(UU,ZZZ\), there is one relation in degree five on the seven words
\[
 UZUZU,\ UZUZZ,\ UZZUZ,\ ZUZUZ,\ ZUZZU,\ ZZUZU,\ ZZUZZ
\] with coefficients \(a,b,c,d,e,f,g\), respectively. Its products on
the left by \(Z,U\) and on the right by \(Z,U\) have column rank at most
two since nine words are allowed in degree six. The nine rows are \[
 (0,d,a,0),\ (0,e,0,b),\ (0,f,0,c),\ (0,g,c,0),\
 (a,0,0,d),\ (b,0,d,0),\ (c,0,e,0),\ (d,0,f,0),\ (e,0,0,g).
\] If \(a\ne0\), rows 1 and 5 span. Rows 2 and 3 force \(b,c,e,f=0\),
then rows 4 and 6 force \(g=d=0\). If \(g\ne0\) and \(a=0\), rows 4 and
9 span. Row 5 forces \(d=0\) if \(e\ne0\), and row 8 forces \(d=0\) in
any case. Rows 6, 7 and 8 then force \(b=e=c=f=0\). If \(a=g=0\) and
\(d\ne0\), rows 1, 5 and 6 contradict the rank bound. Otherwise the rank
is the sum of the ranks of \[
 \begin{pmatrix}e&b\\f&c\end{pmatrix},\qquad
 \begin{pmatrix}b&0\\c&e\\0&f\end{pmatrix}.
\] Each rank must be one, forcing either \(b,c\) or \(e,f\) to be the
only possibly nonzero coefficients. By reversal it suffices to treat the
former. Forbid the leading word in \(UZUZZ,UZZUZ\) as above. The gaps
between \(U\)'s are 1 or 2. The first prohibition prevents a 1 followed
by a 2. The second prevents a 2 followed by any further gap. Hence at
most two constant runs of gaps occur. The alternating factor of length
17 starting with \(U\) is zero by maximal \(U\) count, and \(ZZ(UZZ)^5\)
is zero by minimal \(U\) count in the same polarization of
\((Z+tU)^{17}\). Thus a run of 1-gaps has at most seven gaps and a run
of 2-gaps at most five. With at most two initial and two final \(Z\)'s
this precludes length 67. Only the pure \(a\) or pure \(g\) prohibitions
remain. This proves the list.

\section{Reduction to a pair}\label{reduction-to-a-pair}

\textbf{Theorem.} If \(S\) generates \(M_{34}(F)\) and
\(\dim_F\operatorname{span}(I,S)\ge4\), then its length is at most 66.

Suppose otherwise. After scalar extension choose a failure with
\(d=\dim W\) as large as possible over \(K\). Thus \(3\le d\le5\). By
Section 7 we have \(e_2\ge1\). If \(d\ge4\), then \(e_1+e_2\ge3\), so at
least one of \(e_3,e_4\) is zero. If \(d=3\), then \(e_1+e_2\ge2\), so
at least one of \(e_3,e_4,e_5\) is zero. Take the first zero among these
indices and call it \(k\). Because \(k\le5\), this is a full degree. If
\(k=5\) then \(d=3\) and \(e_2=e_3=e_4=1\).

Use the spaces \(R_j\) furnished by this full degree in Section 8.
Define \(H_j=W^{\otimes j}/R_j\) for \(1\le j\le k\) and \(H_0=K\).
Products are defined up to degree \(k\) by the ideal inclusions from
Section 8. The natural map from the ordinary associated graded component
\(L_j/L_{j-1}\) onto \(H_j\) is well-defined because an actual graded
relation remains zero when padded. Denote the resulting map on \(L_j\)
by \(\pi_j\). Thus \(\ker\pi_k=L_{k-1}\). Write \(J=R_1\),
\(D_0=\ker\pi_1\subset V\) and \(T=\ker\pi_{k-1}\subset L_{k-1}\).

Several consequences will be useful. * \(D_0\) contains \(I\) and
\(D_0 L_j,L_j D_0\subset L_j\) for \(j\ge k-1\), by the vanishing of all
length-at-least-\(k\) words containing a \(J\) letter. * For
\(x\in L_{k-1}\), the conditions \(xV\subset L_{k-1}\) and
\(Vx\subset L_{k-1}\) are each equivalent to \(x\in T\). Indeed each one
implies the corresponding generic endpoint vanishing, and Section 6
identifies either kernel with \(R_{k-1}\). Hence
\(D_0 T,T D_0\subset T\). For example
\(V(T D_0)\subset L_{k-1}D_0\subset L_{k-1}\). * \(D_0V\) and \(V D_0\)
cannot both be contained in \(V\). Otherwise \(D_0\) is closed under
products: for \(a,b\in D_0\), one has \(ab\in V\), \((ab)V\subset V\)
and \(V(ab)\subset V\), hence \(\pi_1(ab)=0\) by the generic endpoint
test. The actions on \(V/D_0\) are balanced modulo the same square
relation as in Section 7. Indeed \((xr)y=x(ry)\) is an actual equality
of degree-two products for \(r\in D_0\), and projecting to \(H_2\) gives
the required tensor identity. The character and ideal argument in
Section 7 would give \(D_0=KI\), contradicting \(d\ge3\).

By transposing the entire setup if necessary, suppose \(V'=D_0V\)
strictly contains \(V\). Transposition reverses products, preserves
lengths and full degrees, and interchanges the two endpoint descriptions
of the kernels. We will prove \((V')^k\subset L_k\). This suffices
because \(V' L_j\subseteq D_0L_{j+1}\subseteq L_{j+1}\) for \(j\ge k\).
Induction then gives \((V')^{66}\subseteq L_{66}\), contradicting
maximality of \(d\).

For \(k=3\), start with \(V D_0 V\subset L_2\) and append \(D_0 V\) to
get a subspace of \(L_3\). For \(k=4\), \(V D_0 V\subset T\) by
projection to \(H_3\). Appending \(D_0 V\) gives a subspace of \(L_3\)
by \(T D_0\subset T\), and appending it again gives a subspace of
\(L_4\). In either case an initial \(D_0\) on the left preserves the
last space, as required.

Suppose \(k=5\). It suffices to show \[
 V D_0 V D_0 V\subseteq T. \tag{6}
\] Indeed appending \(D_0 V\) twice then gives subspaces of \(L_4,L_5\),
respectively, and an initial \(D_0\) preserves \(L_5\). Here
\(D_0=KI+KA\) with \(A\) representing a nonzero member of \(J\). The
cases of (6) containing at least one scalar insertion follow by
projection to \(H_4\). The subspace \(VAVAV\) lies in \(L_4\) since
every length-five word containing \(A\) drops. It remains to show
\(\pi_4(VAVAV)=0\).

Since \(e_2=1\), the kernel of \(L_2/L_1\to H_2\) is one-dimensional.
Choose a lift \(B\in L_2\) of its basis. There are linear forms \(p,q\)
on \(V\) with \[
 vA\equiv p(v)B,\quad Av\equiv q(v)B\pmod{L_1}.
\] In particular \(B^2\in T\) by projection to \(H_4\). Thus
\(B^2v,vB^2\) belong to \(L_4\). Put \(f(v)=\pi_4(B^2v)\) and
\(g(v)=\pi_4(vB^2)\). The stability of \(T\) gives \(f(A)=g(A)=0\). For
all \(v,w,x\in V\), \[
 \pi_4(vAwAx)=p(v)p(w)f(x)=q(w)q(x)g(v). \tag{7}
\] Indeed, group the two products ending in \(A\), or the two beginning
in \(A\). Each error involving a single \(B\) has zero projection to
\(H_4\) because \(\pi_2(B)=0\). Errors without \(B\) have degree at most
three.

If the expression (7) is not identically zero, \(p,q\) are nonzero and
proportional by considering \(w\). Setting \(v=A\) forces \(p(A)=0\), so
\(A^2\in V\). Choose \(z\) with \(p(z)q(z)\ne0\). Grouping \((zA)(Az)\)
gives \[
 zA^2z\equiv p(z)q(z)B^2\pmod{L_3}.
\] As \(A^2\in V\), now \(B^2\in L_3\). The terms with a single \(B\)
also vanish on projection to \(H_3\), so \[
 F:=\pi_3(B^2)=\pi_1(z)\pi_1(A^2)\pi_1(z)/(p(z)q(z)).
\] Moreover \(f(x)=F\pi_1(x)\) and \(g(x)=\pi_1(x)F\), so \(F\ne0\) and
\(\pi_1(A^2)\ne0\). If \(y\in\ker p\) then \(yA\in V\), so
\(yA^2=(yA)A\) has zero projection to \(H_2\). Thus
\(\pi_1(y)\pi_1(A^2)=0\). The kernel of \(p\) contains \(D_0\), because
\(p(I)=p(A)=0\). Its image in \(H_1\) is a line. Since the sole binary
relation in \(H_2\) is \(U^2\), this line and \(\pi_1(A^2)\) are both
along \(U\).

In the classified basis of Section 8, \(\pi_1(z)=aZ+bU\) with \(a\ne0\).
Consequently \(F\) is a nonzero multiple of \(ZUZ\) by the relation
\(U^2=0\). Now \(F\pi_1(z)\) and \(\pi_1(z)F\) are independent in
\(H_4\): the former contains \(ZUZZ\) and the latter \(ZZUZ\) with
nonzero coefficients, and these distinct monomials survive all the
listed degree-four prohibitions. There are no further degree-four
relations in \(H_4\) by the classification and dimension five. This
contradicts (7) with \(v=w=x=z\). This proves (6) and completes the
reduction.

\section{Two additional tests on the remaining
pair}\label{two-additional-tests-on-the-remaining-pair}

First, every degree-17 matrix in \(V\) (meaning minimal-polynomial
degree 17) must have two identical copies of every Jordan chain of a
cyclic matrix of size 17. In fact the proof of VGSA Proposition 7.1
constructs a product of shifts annihilating the matrix with rank
dropping by at least two at each step. At least 17 factors are needed
and the total drop is 34. Thus there are exactly 17 drops of two and the
polynomial is minimal. For each eigenvalue, the drop at the \(i\)-th
occurrence of its shift counts the Jordan blocks at that eigenvalue of
size at least \(i\), since all other shifts are invertible on its
generalized eigenspace. This gives exactly two blocks of the same size
at each eigenvalue.

Second, if \(\dim L_3/L_2=4\), then \(\dim L_2/L_1=3\). Indeed use the
kernels of Section 8 for \(k=3\). By Section 6 and the degree-three gap
classification the binary basis \(U,Z\) has square relation \(UU\) and
either \(UZU\) or \(ZZZ\) as the sole new degree-three prohibition. The
gap argument applies at \(k=3\) because it only needs the lower bound of
five in degree four. Let \(A,B\) lift \(U,Z\) into \(V\). Suppose the
four degree-two products were independent modulo \(V\). Since
\(A^3\in L_2\), write it as a combination of \(A^2,AB,BA,B^2\) plus a
member of \(V\). Commuting with \(A\) and taking the degree-three
component forces the coefficient of \(B^2\) to vanish (the words \(UZZ\)
and \(ZZU\) are independent). When \(UZU\) is allowed, it also forces
the coefficients of \(AB\) and \(BA\) to agree. If that common
coefficient is \(b\) and the linear \(B\) coefficient is \(c\), the
exact commutator says \(b A^2+cA\) commutes with \(B\). It already
commutes with \(A\), so is scalar since \(A,B\) generate. Independence
forces \(b=0\). Thus in either case multiplying the expression for
\(A^3\) on the left by \(A\) gives \(A^4\in L_2\) (when \(UZU\) is
forbidden, the \(BA\) term also drops).

Now \((V+KA^2)^2=L_2\) since \(UU\) vanishes in all contexts of total
degree at least three. Also \(A^2 L_j\subset L_{j+1}\) for every
\(j\ge1\) by the same vanishing. Hence adjoining \(A^2\) does not alter
any word space from degree two onward. That would give a failure with
first-space dimension four, contradicting Section 9.

\section{Remaining case}\label{remaining-case}

A failure would have \(V=KI+KU_0+KZ_0\) for lifts of two symbols from
Section 8. These two matrices generate with the same length, since
adjoining the identity and taking linear spans do not change word
spaces. The choice of basis and of lifts is made over the algebraic
closure. Conversely a counterexample consisting of a pair over an
algebraically closed field would suffice to refute the universal
statement. We have no pair satisfying the required rank conditions and
no contradiction in all five remaining cases. The example in VGSA
Section 1.2 attains length 66. The unconditional upper bound at order 34
from Section 1 is 67.

\section{Exact small checks and limits}
The primary proof through Section 9 relies only on the through-degree-four part of the classification in the full degree-five case; it does not require the degree-eight or degree-nine determinant tests. The independent audit reconstructed all five-exponent tuples with $0\le b_i\le16$ and $\sum b_i=67$ by writing $b_i=16-\delta_i$, where $\sum\delta_i=13$. Their number is $\binom{17}{4}=2380$. The possible maximum adjacent sums have counts:
\begin{center}
\begin{tabular}{rrrrrrrr}
\toprule
Maximum &26&27&28&29&30&31&32\\
\midrule
Count &8&77&275&486&592&565&377\\
\bottomrule
\end{tabular}
\end{center}
Every tuple admits the adjacent split and long prefix used above. The independent audit also checked the shift boundary in an integral companion example with $s=2,p=43$: 228 shift choices and 731 moments agreed; the first excluded shift $(a,v)=(11,19)$ allows twelve left returns. This supports the strict cutoff, not a replacement for its proof.
 
For the four refinement determinants, the displayed column selections and independently selected minors have exact integer determinant values:
\begin{center}
\begin{tabular}{lrrr}
\toprule
Test & Full size & Displayed & Independent\\
\midrule
8 & $55\times966$ & $-1$ & $+1$\\
9a & $21\times220$ & $+1$ & $+1$\\
9b & $13\times220$ & $+1$ & $+1$\\
9c & $26\times220$ & $-1$ & $-1$\\
\bottomrule
\end{tabular}
\end{center}
These units prove generic spanning in every characteristic, including characteristic two where the specialized endpoints may coincide; the claim is not about every fixed pair of endpoints. The review checked the earlier and later code and replayed the six author checks with assertions enabled; the transcript matched exactly. The forbidden-factor avoidance counts at length 67 are respectively 344014, 3061318, 1396673, 86001 and 236586825, counting binary strings only. They disregard additional relations, dependencies and matrix realizability; no one is a counterexample. The known VGSA extremal example has ranks 1155 at length 65 and 1156 at length 66. It attains the bound and is not a falsifier.
 
The frozen evidence has integer witnesses, exact files and replay instructions. The source advertises a Lean repository for its stated results, but this extension has not been checked in Lean, and the cited proof has not been independently formally rebuilt. The manuscript preparation did not rerun the computational checks. A bounded historical literature screen did not establish priority. In particular the surviving $D=17,\ell=67$ pair case remains unresolved; no all-generator or all-order theorem is asserted.
 
\section*{Contribution disclosure}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. The mathematical development, computational checks and preparation of this text used AI assistance. Separate automated reviews examined the mathematical arguments and exact evidence. These checks do not constitute human peer review.

\end{document}